\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{example}[theorem]{Example}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\Ex}{\operatorname{Exit}}
\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\cat}{\operatorname{Cat}_{\infty}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\Sps}{\mathcal S}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/shapes-and-stratifications-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{Diagrams of open sets recover $n$-truncated sheaves exactly when their membership nerves are $(n+1)$-connected\thanks{AI-produced. The results were found, proved and written by GPT-6 Astra (OpenAI), ChatGPT Pro
mode, and checked before posting by Claude Opus~5.5 (Anthropic) at effort max; see the closing paragraph for
who proved, wrote and checked what. No human has checked this text. To the extent that any rights exist in it,
they are dedicated to the public domain under CC0~1.0.}}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode}\date{3 December 2026}
\begin{document}\maketitle
\begin{abstract}
Grothendieck proposed recovering a stratified topos from neighbourhoods of incident strata. We characterize the diagrams of open sets that recover sheaves at any specified truncation level. The nerve of the indices containing each point must be connected through one degree above that level. This condition is necessary on every topological space and gives a sharp bound on the number of intersections needed. Sufficiency follows the stalk computation in Lurie's Seifert--van Kampen theorem; the converse is new. Extending a counterexample of Michel Hua for gluing along covering pairs (hexagon:2611.00125v3, Contre-exemple~74.3), we exhibit a sheaf obstruction on a linear flag after all the prescribed pair and triple incidence pieces are included. For closed strata we classify the types of pointed stable curves for which every nonempty intersection of two stratum closures is one stratum closure. For genuine recursive cone collars we give the corresponding assembly of exit categories.
\end{abstract}
\section{The reconstruction question}
A tube about an origin meets a tube about a line along the line and along the directions transverse to it. Giving a sheaf separately on the line and in the transverse directions does not specify the maps from one to the other. In cote~151, scans~57--61 and~69, Grothendieck proposes gluing the topos from strata, tubes for successive strata, and their punctures \cite{Groth}. His discussion on scan~59 already distinguishes the incidence pieces from the intersections one might want. We first answer the corresponding question when the gluing diagram consists of actual opens.

For a space $X$ and $n\geq0$, write $\Sh_{\le n}(X)$ for the infinity-category of sheaves of $n$-truncated spaces. Such a space has no homotopy above degree $n$. A $0$-type is a set and a $1$-type is a groupoid up to equivalence. The symbol $\Sh^{\mathrm{hyp}}(X)$ denotes the category of hypercomplete sheaves of spaces. Unless qualified, a limit of infinity-categories is a homotopy-coherent limit. For a small category $C$ and a functor $c\mapsto U_c$ to the opens of $X$ ordered by inclusion, let $C_x$ be the full subcategory on $x\in U_c$, and write $K_x=|N C_x|$ for the homotopy type of its nerve.
\begin{theorem}[Pointwise descent]\label{thm-pointwise-descent}
Let $X$ be any topological space and $C\to\mathrm{Open}(X)$ any small diagram. For each integer $n\ge0$, restriction induces an equivalence
\[
 \Sh_{\le n}(X)\longrightarrow\lim_{c\in C^{\mathrm{op}}}\Sh_{\le n}(U_c)
\]
if and only if $K_x$ is nonempty and connected and $\pi_j(K_x,b)=0$ for $1\le j\le n+1$ and every basepoint $b$, for each $x\in X$. Restriction for hypercomplete sheaves of spaces is an equivalence if and only if each $K_x$ is weakly contractible. At $n=0$ the condition is also equivalent to the ordinary sheaf topoi $\Sh(U_c)$ having $\Sh(X)$ as their bicategorical colimit with its canonical cocone.
\end{theorem}
In particular one can delete an overlap precisely when the modified diagram still passes the stated pointwise test. For set-valued sheaves the test asks that every two paths in the incidence diagram with the same endpoints become equal after inverting its arrows. For groupoid-valued stacks it also detects two-dimensional spheres.
\begin{corollary}[Sharp intersection bound]\label{cor-sharp-intersections}
For an arbitrary open cover, its nonempty index subsets of size at most $n+3$, with the associated intersections and inclusions, recover $\Sh_{\le n}(X)$. No smaller uniform bound works.
\end{corollary}
Lurie's Seifert--van Kampen theorem \cite[Theorem~A.3.1]{HA} identifies a homotopy colimit of singular complexes when the very same $K_x$ are weakly contractible. The proof constructs the colimit of the open subobjects in the hypercomplete topos before applying singular realization. Dugger and Isaksen prove the corresponding weak equivalence for open hypercovers \cite[Theorem~1.3]{DI}. Macpherson proves section descent for a hypercomplete sheaf along a poset atlas of opens, by constructing a cofinal hypercover \cite[Theorem~1.4, Proposition~3.2 and Theorem~9.8]{Macpherson}. On a space his atlas condition requires a nonempty cofiltered membership poset at each point. A contractible membership nerve may lack lower bounds: the poset $a<c>b$ has a terminal element but no common lower bound for $a,b$. Even the full hypercomplete conclusion here applies to this diagram of identical opens. At finite height Corollary~\ref{cor-sharp-intersections} measures exactly how far the intersection diagram may be truncated. Here the invariant is the whole category of sheaves of a specified height. This change of invariant permits a converse: its test objects can be concentrated at a chosen point, including a nonclosed point.

There is a second question if the pieces are closed. Grothendieck's intersection condition in cote~151, scan~54, asks for intersections represented by single members of a family. For the dual graphs of stable curves this has a precise range. For nonnegative integers $g,m$, a stable graph of type $(g,m)$ is a finite connected multigraph, possibly with loops, equipped with $m$ individually labelled legs and nonnegative vertex weights $g_v$. Its valence $d_v$ includes its legs and counts a loop twice. We require $2g_v-2+d_v>0$ and $g=\sum_vg_v+|E|-|V|+1$. Contracting a nonloop adds the endpoint weights, and contracting a loop adds one to the weight of its vertex. Write $H\le G$ when $H$ contracts to $G$, on isomorphism classes preserving all leg labels.
\begin{theorem}[Intersections of stable-graph types]\label{thm-stable-intersections}
Let $g,m\ge0$ be integers with $2g-2+m>0$. Every pair with a common refinement has a greatest common refinement in the preceding order exactly for
\[
 g=0,\ m\ge3;\qquad g=1,\ 1\le m\le3;\qquad (g,m)=(2,0).
\]
Equivalently, exactly in these types every nonempty intersection of two stable-graph stratum closures in the complex analytic moduli stack of stable $m$-pointed genus-$g$ curves is the closure of a single graph stratum, as a statement about underlying sets.
\end{theorem}
The statement about closures uses the specialization order on dual graphs \cite[\S2.2, stable graph stratification]{Jansen}. Our earlier paper on the forgetful functor \cite[Theorem~1.1 and Proposition~6.1]{Ours} identifies the obstruction to Grothendieck smoothness when one forgets a marked point. It distinguishes that question from the existence of meets and already exhibits failure at $(2,1)$. Theorem~\ref{thm-stable-intersections} classifies the latter property in all types. The exit category of the stack exists throughout the stable range by Jansen's Theorem~6.7 \cite{Jansen}. Schmitt and van Zelm retain the contraction maps themselves in their generic structures on common refinements \cite[Definition~2.10 and Example~2.11]{SvZ}; their indexing is finer than a poset of isomorphism classes. The graph poset records the closures, while this category also carries the automorphisms of marked degenerations.

\section{Proof overview}\label{sec-overview}
The disjoint union of the opens is too large and its union forgets all the identifications. The colimit of the diagram of opens inside the topos of sheaves of spaces keeps precisely the intervening homotopies. Its stalk at $x$ is $K_x$. The spaces of objects and arrows of the category of sheaves of $n$-types are themselves $(n+1)$-types. This proves sufficiency after truncating the colimit. For necessity, the based path fibration on the first nontrivial Postnikov section of $K_x$ supplies local data that no global stalk can have. On a linear flag the failure has a simpler witness: two normal restriction maps have different image sizes. Closed strata lead instead to common refinements under edge contraction. Labelled trees are reconstructed from compatible splits; in positive genus two different distributions of loops or marked vertices obstruct uniqueness.
\section{Testing descent at a point}
The following proof works with two nested universes so that the space of sheaves of small objects is available as an object of the larger universe. Write $h_U$ for the subterminal sheaf represented by $U$, and put
\[
 T=\colim_{c\in C}h_{U_c}\quad\text{in }\Sh_{\infty}(X).
\]
The stalk functor preserves colimits and takes $h_U$ to a point or the empty space according as $x\in U$ or $x\notin U$. The simplicial replacement for its colimit has an $r$-simplex for each chain $c_0\to\cdots\to c_r$ with $x\in U_{c_0}$. An inclusion carries membership forward, so this is exactly $NC_x$. In particular $T_x\simeq K_x$. This is the stalk calculation in Lurie's proof of \cite[Theorem~A.3.1 and Lemma~A.3.9]{HA}.

\begin{proof}[Proof of Theorem~\ref{thm-pointwise-descent}]
As the proof overview in Section~\ref{sec-overview} says, sufficiency follows Lurie's stalk computation above, after truncation; the converse, which is new here, tests the diagram with the based path fibration on the first nontrivial Postnikov section of $K_x$.
For $j=0,1$ denote by $F_j(U)$ the maximal subgroupoid of $\Fun([j],\Sh_{\le n}(U))$, where $[0]$ is a point and $[1]$ a single arrow. Both are sheaves of spaces. Indeed sheaves on an open cover descend by the slice descent property of an infinity-topos \cite[Theorem~6.1.3.9(3), Proposition~6.1.3.10]{HTT}, applied to the \v Cech diagram; being $n$-truncated can be checked on that cover. Taking arrows and maximal subgroupoids preserves limits. The spaces $F_j(U)$ are $(n+1)$-truncated. For objects this follows because their paths are equivalences, a union of components in an $n$-truncated mapping space. For arrows, mapping spaces are homotopy pullbacks of three such spaces (source, target and commutativity), and equivalences again select components.

Suppose $\tau_{\le n+1}K_x\simeq *$ for all $x$. Stalks commute with truncation, and a stalkwise equivalence between truncated sheaves is an equivalence by \cite[Lemma~A.3.9]{HA} and the hypercompleteness of truncated objects. Hence $\tau_{\le n+1}T\simeq1$. For either of our two sheaves $F_j$, the universal property of truncation and the defining colimit give
\[
 F_j(X)=\Map(1,F_j)\simeq\Map(T,F_j)
                \simeq\lim_{c\in C^{\mathrm{op}}}F_j(U_c).
\]
The result at $j=0$ gives essential surjectivity. Taking the fibre over any pair of objects of the source-target map at $j=1$ gives full faithfulness. For the hypercomplete assertion, if the $K_x$ are weakly contractible the hypercompletion of $T$ is terminal by the same stalk theorem. The colimit of these opens in the hypercomplete topos is thus $1$. Slice descent applied there gives the assertion, since the slice over an open is the hypercomplete topos of that open. This last identification also follows directly: restriction and pushforward for an open identify sheaves over its subterminal with sheaves on that open, and hypercovers over the open give exactly the relative hypercover tests there.

Conversely, choose a point $x$. If $C_x$ is empty, the direct images of the empty set and the singleton along $\{x\}\hookrightarrow X$ have the same restrictions everywhere in $C$ and different stalks at $x$. Thus restriction is not an equivalence. If $K_x$ has two or more components, give one component singleton fibres and the rest empty fibres. For $c\in C_x$ take the direct image of its fibre along $i_{x,c}:\{x\}\hookrightarrow U_c$; elsewhere take the terminal sheaf. This defines compatible data: on any open $V$ the direct image of $A$ has value $A$ if $x\in V$, and $*$ otherwise. No global stalk can have both cardinalities.

Suppose now that $K=K_x$ is connected and choose $b\in K$. Write $P=\tau_{\le n+1}K$ with truncation map $u:K\to P$. For hypercomplete sheaves use $P=K$ and $u=1$. On $K$ take the local system with fibre at $y$ the space of paths in $P$ from $u(b)$ to $u(y)$. These fibres are $n$-types in the finite case. Along arrows of $C_x$ use transport, or inverse transport for the contravariant restriction convention; this defines the same local system under the canonical equivalence of a groupoid with its opposite. Apply the preceding direct images objectwise and terminal extension off $C_x$. Compositions and their coherences restrict correctly since an arrow in $C$ can enter $C_x$ but cannot leave it. All these sheaves are hypercomplete in the unbounded case as well: mapping into $i_{x,c*}A$ tests a map on its stalk at $x$, so it inverts every infinitely connective map.

If the resulting datum descended, its stalks along $C_x$ would be coherently constant, with value the stalk of the global object at $x$. This value is nonempty, as seen at $b$. A nonempty constant system has a section, so the pullback along $u$ of the endpoint fibration starting at $u(b)$ would have a section. Such a section is precisely a homotopy from the constant map to $u$. In the finite case passage to the $(n+1)$-truncation then makes the identity of $P$ nullhomotopic; in the unbounded case it makes the identity of $K$ nullhomotopic. This proves necessity.

It remains to check the assertion about ordinary topoi. If restriction of sheaves is an equivalence, compatible geometric morphisms from the $\Sh(U_c)$ to a fixed Grothendieck topos $\mathcal Y$ give compatible inverse-image functors. They glue objectwise and on arrows to a functor $\mathcal Y\to\Sh(X)$. The $U_c$ cover $X$, and on a cover finite limits and colimits can be tested by restriction. Hence the glued functor is left exact and preserves all small colimits. A colimit-preserving functor between presentable categories is a left adjoint \cite[Corollary~5.5.2.9]{HTT}. Natural transformations glue objectwise as well. This gives the bicolimit universal property. Conversely the object classifier $\mathbf{Set}^{\mathrm{FinSet}}$ tests precisely descent of ordinary sheaves. For clarity, a geometric morphism into this presheaf topos is classified by the left-exact functor on $\mathrm{FinSet}^{\rm op}$ sending a finite set $S$ to $A^S$. Such functors and transformations are precisely objects $A$ and their arrows: finite sets are finite coproducts of a singleton, and equalizers in the opposite category impose only identifications of coordinates. The geometric morphism classification is Diaconescu's theorem for a finite-limit category with trivial topology \cite[\S4.3, pp.~116--118]{Johnstone}. This proves the last equivalence.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{cor-sharp-intersections}]
At a point belonging to the cover members indexed by the nonempty set $J$, the membership category is the opposite face poset of the $(n+2)$-skeleton of the simplex on $J$. Its realization is the barycentric subdivision of that skeleton. The simplex is contractible and its skeleton includes all cells of dimension through $n+2$. Cellular approximation therefore makes the skeleton $(n+1)$-connected, also for infinite $J$. For sharpness take $n+3$ copies of a point and omit the full intersection. The membership nerve is a subdivision of the boundary of an $(n+2)$-simplex, hence has homotopy type $S^{n+1}$. Theorem~\ref{thm-pointwise-descent} detects the omission. The bound applies to a uniform rule for every cover; individual redundant members can be deleted directly using that theorem.
\end{proof}
For example, three identical opens with their three pairwise intersections have a hexagon as their membership nerve. Transport around the hexagon can interchange the elements of a two-element set. Including the triple fills the cycle. Four identical opens with all their triples have a simply connected membership nerve of type $S^2$. Thus they suffice for sheaves of sets, while groupoid-valued stacks can still detect the missing quadruple. For ordinary topoi this second example also distinguishes the bicategorical colimit from the homotopy colimit of the shapes: over a point each local shape is a point, and the latter colimit is $S^2$.

\section{Neighbourhoods of incident strata}
To apply the pointwise test to tubes, one must first know that they cover by opens. Let $I$ be a poset indexing closed subsets $X_i$ with $X=\bigcup_i X_i$, $X_i\subset X_j$ for $i\le j$, and
\[
 X_i\cap X_j=\bigcup_{h\le i,j}X_h .
\]
Put $I_x=\{i:x\in X_i\}$, $S_i=X_i\smallsetminus\bigcup_{h<i}X_h$ and $R_i=\bigcup_{i\nleq j}X_j$.
\begin{proposition}[Open tubes and synchronized germs]\label{prop-synchronized-tubes}
Suppose each $I_x$ has a least element and each $R_i$ is closed. These hypotheses hold for a locally finite closed family as above. For any simultaneous open neighbourhoods $N_i\supset X_i$, the sets $W_i=N_i\smallsetminus R_i$ are an open cover. Their intersections of at most $n+3$ members recover sheaves of $n$-types. For ordinary topoi the three synchronized \v Cech degrees, viewed as pro-topoi over simultaneous shrinkings, have bicolimit the constant pro-topos $\Sh(X)$.
\end{proposition}
\begin{proof}
The least element $i$ of $I_x$ satisfies $x\notin R_i$ and $x\in X_i\subset N_i$. If the family is locally finite then $I_x$ is finite and nonempty, and the intersection formula makes it downward directed. Successively taking lower bounds in this finite set provides its least member. Each $R_i$ is a locally finite union of closed sets. The assertion about intersections follows from Corollary~\ref{cor-sharp-intersections}.

For the pro assertion let $C_q^\alpha$ be the sheaf topos of the disjoint union of all $(q+1)$-fold ordered intersections at choice $\alpha=(N_i)_i$, for $q=0,1,2$. At each stage the three degrees express sheaves, overlap isomorphisms and the cocycle relation, so yield the usual bicolimit by open-cover gluing \cite[Tags 00AL and 00AN]{Stacks} and the functorial argument above. For a pro-target $(Y_b)$, the mapping category out of $(C_q^\alpha)_\alpha$ is, by definition, $\mathrm{bilim}_b\,\mathrm{bicolim}_{\alpha}\mathrm{Hom}(C_q^\alpha,Y_b)$ in the 2-pro-category. The tuple index, oppositely directed for maps out, is filtered. A pseudocone on the finite category $\Delta_{\le2}$ involves finitely many objects, arrows and equations; each is represented at a single stage after a common refinement, and equality of two such systems can likewise be witnessed there. Thus this filtered bicolimit commutes with the finite bilimit over the three degrees. Interchanging the two bilimits and applying stagewise descent gives $\mathrm{bilim}_b\mathrm{Hom}(\Sh(X),Y_b)$. All refinements induce the identity on the augmentation, proving the assertion even for infinitely many indices.
\end{proof}
The locally finite condition can indeed be weakened: an infinite chain of repeated supports $X_i=X$, indexed by the nonnegative integers, satisfies both displayed hypotheses. For all the closed singletons of $\mathbb R$ indexed discretely, the deleted sets fail to be closed and their purported tubes are singletons. 
\begin{proposition}[Taking the limit before gluing]\label{prop-tube-collapse}
For a closed subset $Y$ of a regular Hausdorff space $X$, the inverse limit of the sheaf topoi of its open neighbourhoods, with the inclusion maps, is $\Sh(Y)$. The corresponding inverse limit for the punctured neighbourhoods is the empty topos.
\end{proposition}
\begin{proof}Inclusions of subtopoi are fully faithful on categories of incoming geometric morphisms. Their limit therefore selects the morphisms factoring through all of them. For each $x\in X\smallsetminus Y$, regularity gives an open $V_x\ni x$ disjoint from an open neighbourhood $N_x$ of $Y$. If $f:\mathcal E\to\Sh(X)$ factors through every neighbourhood of $Y$, its inverse image of the open $V_x$ is initial, since the inverse image of $N_x$ is terminal. These opens cover the complement. Thus $f$ factors through its complementary closed subtopos $\Sh(Y)$ by the closed-subtopos universal property \cite[3.52 and Theorem~4.27]{Johnstone}. Conversely every such factorization lies in every open neighbourhood. A factorization through all punctured neighbourhoods would factor through both $Y$ and its complementary open, whose intersection is the empty subtopos.\end{proof}
\begin{proposition}[Pullback of a neighbourhood germ]\label{prop-tube-basechange}
Under a continuous map $f:Y\to X$ the deleted sets pull back with the same index order, even when supports coalesce. Shrinking neighborhoods commutes cofinally with pullback at $Z\subset X$ precisely if $\overline{f(F)}\cap Z=\varnothing$ whenever $F\subset Y$ is closed and $F\cap f^{-1}(Z)=\varnothing$. Closed maps satisfy the condition.\end{proposition}
\begin{proof}Pullback of the union defining $R_i$ commutes with its fixed index union. The requested open neighbourhood of $Z$ must miss $f(F)$, where $F$ is the complement of the prescribed source neighbourhood. It exists exactly under the stated closure condition. If $f$ is closed, that closure is $f(F)$ itself.\end{proof}
 The open inclusion $(0,1]\subset[0,1]$ fails at $Z=\{0\}$.
\begin{proposition}[The missing normal map]\label{prop-normal-map}
For the closed flag $O=\{0\}\subset L=\mathbb R^d\times\{0\}\subset X=\mathbb R^{2d}$, $d\ge1$, the diagram below of strata and pair and triple incidence germs admits sheaves of sets which are incompatible on every actual intersection of the two ambient tubes. For $d\ge2$ all three strata are connected.
\end{proposition}
Here the three strata are $O$, $L^\circ=L\smallsetminus O$ and $U=X\smallsetminus L$. Write $[A]_Z$ for the inverse system of neighbourhoods of $A$ in $Z$. The tubes are $P=[O]_L$, $Q=[L]_X\smallsetminus O$ and $R=[O]_X$. Their punctures are $P'=P\smallsetminus O$, $Q'=Q\smallsetminus L$ and $R'=R\smallsetminus L$. Each tube receives its lower stratum and its puncture, and the puncture maps to the upper stratum. Include the maps $P\to R$ and $R'\to Q'$ and their composites. For this three-label flag the triple pieces of the prescription repeat $R',R',R$ and give the same comparisons. For the covering pairs alone, Michel Hua shows that the diagram does not recover even the space: for the plane stratified by a line and a point on it, the colimit of the pieces in topological spaces is the plane with a strictly finer topology, with a proof checked in Lean \cite[Contre-exemple~74.3, p.~376]{Hua}. The assertion here is about sheaves, and it retains the comparisons for the nonsuccessive pair as well.
\begin{proof}
Let $D=\{0,1\}$. On the closed set $L$ and on its complement take the constant sheaf with fibre $D$. There are two ways to assemble these restrictions. More explicitly, send $X$ to the two-point ordered space $0<1$, with upward opens, by taking $L$ to $0$. Pull back the sheaf on this ordered space defined by an arrow $D\to D$: its values on the whole space and on the singleton open are $D$, with that arrow as restriction. Use the constant-zero arrow on $R$ and the identity on $Q$. Their restrictions to pieces contained in $L$ or in $U$ are canonically the same constant sheaves. Use those sheaves everywhere else and use identity comparisons. This gives the asserted compatible diagram, including the two extra arrows.

After any simultaneous shrinking take $z\in L^\circ$ in the neighbourhood of the origin defining $R$. Both ambient tubes contain a ball about $z$. Restrict to a short normal half-ray in that ball, starting at $z$. For the two sheaves just constructed the restriction from the endpoint stalk to the nearby one-sided sections is respectively constant and bijective. Explicitly a section on a sufficiently short interval containing the endpoint is determined by an element of the endpoint fibre; on its open remainder it is the locally constant section with value the image of that element. Thus even independent permutations of the two stalks cannot identify the restriction maps: their ranks are one and two. The sheaves in the two ambient tubes cannot both be restrictions of a single sheaf. Finally $L^\circ$ retracts to $S^{d-1}$ and so does $U$, which gives connectedness as asserted.
\end{proof}
For successor pairs alone in dimension one there is no ambient origin tube in the diagram. Take singleton stalks on both rays and at the origin, and $D$ on the upper half-plane. In the punctured line tube use the value $0$ on normal restrictions from the positive ray and $1$ from the negative ray. Such a sheaf exists there by using the two local half-ray models just constructed and gluing along opens in the half-planes with their identity maps. Use a singleton in the lower half-plane. A global section over any sufficiently small disk representing the origin germ would be locally constant on the connected upper half-disk but would have to assume both values. This also proves the successor obstruction at the sheaf level.

\section{Closed intersections and stable graphs}
A shared refinement of two closed strata represents one common specialization. Whether there is a greatest such refinement determines whether the entire set of common specializations is represented by one label. Indeed each stratum in the closure of a graph stratum has a graph obtained by adding edges to its graph, and every stable graph occurs \cite[\S\S2.1--2.2, Appendix~A]{Jansen}. Thus for the finite graph poset the underlying closure is the principal lower set, and two principal lower sets intersect in another principal lower set exactly when a meet exists.

\begin{proof}[Proof of Theorem~\ref{thm-stable-intersections}]
As the proof overview in Section~\ref{sec-overview} says, trees are reconstructed from their splits, which gives the meets for $g=0$; for the other types we give two incomparable minimal common refinements, except in the four types $(1,1)$, $(1,2)$, $(1,3)$ and $(2,0)$, which a finite enumeration settles.
When $g=0$ the graph is a tree with rational vertices. The argument is the split description of Buneman, as in \cite[Theorem~3.1.4]{SempleSteel}. Removing an internal edge gives a bipartition of the legs into two sets each of size at least two. Fix a root leg. Orient each split by the part avoiding the root. The resulting subsets are nested or disjoint. Their inclusion order reconstructs the tree: take the whole set of nonroot legs as the root cluster, attach each split cluster to its smallest strict ancestor, and attach each labelled leg to the smallest cluster containing it. The root leg attaches to the root cluster. Distinct edges give distinct splits, since an unmarked two-valent vertex is excluded. Contracting edges removes their splits. For a pair with a common refinement take the union of its two split families. It is contained in the family of every common refinement; contraction of all other edges realizes it. The reconstruction just given proves uniqueness.

For $g\ge3$ use a one-edge bridge of weights $1,g-1$ with all legs on its second vertex and a one-loop graph of weight $g-1$ with those legs. Both are contractions of (i) a loop on a weight-zero vertex bridged to a weight-$(g-1)$ vertex and (ii) a bridge of weights $1,g-2$ with a loop on its second vertex. Keep all legs on the second vertex. The first graph has a weight-zero vertex and the second has none. Either two-edge graph loses the common-refinement property after one contraction, since the two one-edge targets are distinct. In genus two with at least one leg use instead a loop on a weight-zero vertex bridged to a weight-one vertex. Put all legs on the former vertex in one copy and the latter in the other. The loop contraction gives the same marked bridge up to isomorphism, and the bridge contraction gives the same marked loop. The legs distinguish the two refinements.

For genus one with $m\ge4$, take a rational two-edge cycle with the leg $1$ alone on one vertex, and a second such cycle with leg $2$ alone there. One common refinement is a triangle with leg groups $\{1\},\{2\},\{3,\dots,m\}$. Another is a square whose cyclic groups are $\{1\},\{3\},\{2\},\{4,\dots,m\}$. To continue to refine both target cycles, each of $1$ and $2$ must remain on a vertex disjoint from every other leg. Each edge of the square meets one of those two vertices, so no contraction of it can retain both refinements. The triangle is minimal because its two-edge targets are distinct. These incomparable minimal common refinements finish the negative cases.

Here is a finite proof of the four remaining cases. A row denotes a graph by its tuple of vertex weights, the vertices of the successive numbered legs, and its multiset of unordered pairs of vertices. Vertices are numbered from zero. To enumerate the rows, for $1\le v\le2g-2+m$ list the tuples $w\in\{0,\ldots,g\}^v$ with $\sum w_i\le g$. Choose exactly $g+v-1-\sum w_i$ vertex pairs, with repetition, and an arbitrary length-$m$ leg tuple. Keep a row if the pairs connect the vertices and $2w_i+d_i\ge3$ for each $i$. Use the lexicographically least triple among vertex numberings, after first sorting the pairs. The bound on $v$ follows by summing $2w_i-2+d_i\ge1$ over all vertices, so every type occurs. To avoid printing meets in a $23\times23$ square, the following table gives all one-edge contraction sets, sufficient to check every intersection. Within each type order rows by edge count, then by their triple lexicographically. Thus, for instance, in $(2,0)$ rows 2 and 3 are the loop and bridge; they have the greatest common refinement in row 5.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
type & one-edge contraction sets in row order\\\midrule
$(1,1)$ & $\varnothing;\ 1$\\
$(1,2)$ & $\varnothing;\ 1;\ 1;\ 23;\ 2$\\
$(2,0)$ & $\varnothing;\ 1;\ 1;\ 2;\ 23;\ 45;\ 4$\\
$(1,3)$ rows 1--6 & $\varnothing;\ 1;\ 1;\ 1;\ 1;\ 1$\\
rows 7--13 & $23;\ 2;\ 24;\ 2;\ 25;\ 26;\ 2$\\
rows 14--18 & $34;\ 35;\ 36;\ \{7,9,14\};\ \{8,9\}$\\
rows 19--23 & $\{7,11,15\};\ \{10,11\};\ \{7,12,16\};\ \{12,13\};\ \{8,10,13\}$\\\bottomrule
\end{tabular}
\end{center}
Here $23$ denotes $\{2,3\}$ and similarly for other two-digit entries outside braces. If $P_k$ is the displayed set in row $k$, define $A_k=\{k\}\cup\bigcup_{h\in P_k}A_h$ in increasing row order. For each $i<j$ form $J=\{k:\{i,j\}\subset A_k\}$. A nonempty $J$ has a greatest member exactly when $J\cap\bigcap_{k\in J} A_k$ is nonempty. The respective counts of empty $J$, nonempty $J$ with a greatest member, and nonempty $J$ without one are
\[
\begin{array}{c|rrrr}
(g,m)&(1,1)&(1,2)&(2,0)&(1,3)\\\hline
\text{empty}&0&2&3&146\\
\text{greatest member}&1&8&18&107\\
\text{no greatest member}&0&0&0&0 .
\end{array}
\]
All diagonal pairs have their evident meet. This exhausts the stable types.
\end{proof}
\begin{proposition}[Closed reconstruction]\label{prop-closed-reconstruction}
For the locally finite closed family of Proposition~\ref{prop-synchronized-tubes}, its colimit in topological spaces is $X$. If every $S_i$ is nonempty, $i\mapsto X_i$ is an order embedding and nonempty binary intersections are single members exactly when pairs with a common lower bound have meets. In an abstract finite poset diagram of closed embeddings, the maps to its colimit are closed embeddings exactly when no zigzag identifies distinct points in one member. For a finite meet-semilattice a sufficient condition is that $X_{i\wedge j}\to X_i\times_{X_k}X_j$ be an isomorphism whenever $i,j\le k$. Then the images intersect in the image of $X_{i\wedge j}$.
\end{proposition}
\begin{proof}
The representatives of $x$ all come from its least containing index. This gives the set colimit. A subset closed in each $X_i$ is a locally finite union of closed subsets of $X$, hence closed. The set colimit therefore has the right topology. If $X_i\subset X_j$, a point of $S_i$ lies in $X_j$ and its least index is $i$, so $i\le j$. The assertions about meets follow from the intersection formula and this reflection of order.

For the abstract diagram, form the quotient of its disjoint union under transition identifications. The zigzag condition says precisely that its restrictions to the members are injective. In that case a path revisiting an index revisits the same point; deleting the loop leaves a simple index path. Transporting a closed subset along a simple path uses only images under closed embeddings and inverse images of closed sets. Since there are finitely many simple paths, its saturation is closed on every member, hence closed in the quotient. This proves closed embedding. Under the stated pullback condition, any zigzag has representatives in one lower member: start at its first index, keep the current lower representative on an upward step, and on a downward step lift through the pullback of the previous lower member and the new index inside the previous upper member. The resulting lower point has index bounded by both endpoints. It then maps into their meet, proving the intersection assertion; equal endpoints prove injectivity.
\end{proof}
For a counterexample, use the seven proper subsets of a three-element set with their inclusion order. Put one point $*$ at its empty subset and the discrete set $\{*,0,1\}$ at all others. Fix $*$ on all maps and identify $0,1$ by identity maps except along one singleton-to-doubleton arrow, where they are exchanged. The strict composable pairs all start at the empty set, so the maps define a diagram. The six nonempty proper subsets form a circuit along which transport interchanges the two points. Thus the indexing meet-semilattice alone gives no embedding conclusion.

A different compatibility issue arises for arrows that vary in a family. Grothendieck asks in cote~120, scan~025 whether a finite diagram of tame spaces over one base becomes simultaneously constant on pieces away from a nowhere dense set. He singles out nested inclusions. Here simultaneous constancy means isomorphism of the entire diagram with a fixed fibre diagram times the base piece.
\begin{example}[Parallel arrows on a circle]\label{ex-tube-parallel-rotations}
A finite chain of semialgebraic subsets of a fixed semialgebraic family is simultaneously trivial on a finite semialgebraic partition of its base. Over the real interval there is a pair of parallel semialgebraic arrows between compact circle families for which no nonempty open subinterval has mutually isomorphic fibre diagrams. Over any real closed field this same family has infinitely many distinct fibre diagram types.
\end{example}
\begin{proof}
For inclusions apply Hardt's theorem to the projection, with every subset marked. Restrictions of the same trivialization commute with the inclusions \cite[Theorem 5.22]{CosteHardt}. For the parallel arrows take the identity and multiplication on the unit circle by $c+i\sqrt{1-c^2}$, with $-1\le c\le1$. An isomorphism of two fibre diagrams consists of two homeomorphisms; commutation with the identity forces them to agree. It would therefore conjugate the two rotations and preserve their order. On the real upper semicircle both rational and irrational multiples of a full turn occur on every open arc. These give finite and infinite order respectively. Even without the density assertion, the real algebraic upper semicircle contains a primitive $n$-th root of unity for every $n\ge3$. Their images in the complexification of any real closed field have the same distinct orders. Thus finitely many constant pieces cannot suffice over such a field either. The argument uses isomorphisms of diagrams, not merely the separate product structures of the two circle families.
\end{proof}

\section{When a germ has one representative}
Passing from a punctured-neighbourhood germ to a sheaf on one tube imposes a uniformity condition. Let $i:Y\hookrightarrow X$ be closed and $j:U\hookrightarrow X$ its open complement. Ordinary recollement identifies a sheaf with a triple
\[
 L\in\Sh(U),\qquad E\in\Sh(Y),\qquad
 a:E\longrightarrow i^{-1}j_*L .
\]
This is Artin--Wraith gluing \cite[Theorem~4.27]{Johnstone}, also the set-valued form of \cite[Example~A.8.4]{HA}: the inverse sends a triple to $j_*L\times_{i_*i^{-1}j_*L}i_*E$, as one checks on the two kinds of stalks. Constructibility for this two-part partition requires $L$ and $E$ locally constant, with no cardinality restriction. Write $\mathrm{Loc}(Z)$ for that category.

\begin{proposition}[Uniform representation]\label{prop-uniform-tube}
Let $\mathcal T$ and $\mathcal T^*$ be the filtered bicolimits of $\mathrm{Loc}(N)$ and $\mathrm{Loc}(N\smallsetminus Y)$ over shrinking open $N\supset Y$. Denote the restrictions by $r:\mathcal T\to\mathrm{Loc}(Y)$, $s:\mathcal T\to\mathcal T^*$ and $t:\mathrm{Loc}(U)\to\mathcal T^*$. The functor from triples $(L,B,\phi:sB\to tL)$ to two-part constructible sheaves is an equivalence over the categories of stratum restrictions exactly if $r$ is an equivalence and for each $B,L$ the map
\[
 \mathrm{Hom}_{\mathcal T^*}(sB,tL)\longrightarrow
 \mathrm{Hom}_{Y}(r B,i^{-1}j_*L)
\]
is bijective. Even on a compact metric space with two strata, surjectivity can fail.
\end{proposition}
\begin{proof}
A representative of $\phi$ on a punctured neighbourhood induces the arrow on $Y$ by applying open direct image and restricting to $Y$. Shrinking does not alter it. If $r$ is an equivalence, transport along a quasi-inverse. The fibres over each pair of stratum objects, with identity base arrows, are now just the two sets displayed. A pair of morphisms gives a morphism of triples on either side precisely if the square of attaching maps commutes. Naturality of the displayed bijections identifies those conditions. Conversely, set $L$ terminal. The resulting categories are $\mathcal T$ and $\mathrm{Loc}(Y)$, so an equivalence over the restriction categories forces $r$ to be an equivalence. Both projections admit transport along base isomorphisms. Their ordinary fibres therefore compute their isofibres, and after identifying $B$ with its restriction by $r$, equivalence on fibres means precisely the displayed bijections.

For the failure, take $Y=\{0\}$ in the union in $\mathbb R^2$ of circles of radius $1/k$ centred at $(1/k,0)$, $k\ge1$. Every punctured circle is an open interval. Let $L$ be constant with fibre $\{0,1\}$ and let $E=\mathbb N$ at the origin. Give its $k$th element a section germ on the punctured neighbourhood obtained by deleting the point opposite the origin on the $k$th circle. Set it equal to one on the upper part of this particular circle, zero on the lower part and zero on all other circles. It is locally constant away from the origin. These individual germs define an attaching map by recollement. If it had a representative on one punctured neighbourhood, shrink to a neighbourhood trivializing its locally constant source at the origin. This still contains a whole sufficiently small circle. The section representing the corresponding element has unequal germs on the two arms, which is impossible on that connected punctured circle. Relabelling the source fibre merely permutes these requirements.
\end{proof}
A retraction of a fixed tube $N$ onto $Y$ gives a simpler local test. With $p:N\smallsetminus Y\to Y$ the restricted retraction, the map $p_*(L|_{N\smallsetminus Y})\to i^{-1}j_*L$ controls its attaching arrows by adjunction. It works for all $E$ on every open of $Y$ exactly when it is an isomorphism: testing the singleton sheaf recovers sections on each open. In a locally trivial cone bundle with compact link and contractible base charts, sections of a local system are unchanged by shrinking the radial interval or the base chart. Compactness of the link makes these tubes cofinal at each point of the base, so the comparison is an isomorphism there.
When $N^*=N\smallsetminus Y$, $Y$ and $U$ are connected and satisfy the usual local path-connectedness and semilocal simple connectivity assumptions for monodromy, write $D=\pi_1(N^*)$, $Q=\pi_1(Y)$, and let $L_0$ be the open-fibre set restricted to $D$. If $p_*:D\to Q$ is onto with kernel $J$, a $D$-equivariant attaching map from a $Q$-set $E_0$ is exactly a $Q$-map $E_0\to L_0^J$: every image is fixed by $J$, and $D/J$ acts on its fixed points. For a fibration with connected fibre $K$, the exact homotopy sequence identifies $J$ with the quotient of $\pi_1(K)$ by the image of $\pi_2(Y)$. The Hopf bundle has $K=S^1$ but $J=0$. Grothendieck's notes come to this quotient in cote~151, scans~32--34 and~60--61 \cite{Groth}, as read by GPT-6 Astra (OpenAI), ChatGPT Pro mode, in November 2026. Disconnected fibres require the full fundamental groupoids. On a nondiscrete Cantor space the ordinary groupoid even allows an isolated change of stalk cardinality at any single point, which a locally constant sheaf cannot realize.

\section{The information in a link}
There are two geometric settings in which one can describe the overlap with the complement. A deformation gives a homotopy link; a bundle of cones also gives directed gluing for exit paths. We state the hypotheses separately.

\begin{proposition}[Forward-tame germ]\label{prop-tame-germ}
Let $Y$ be closed in a metric space $Z$, let $L$ be a subset with $Z=Y\cup L$, and let $N$ be an open neighbourhood of $Y$. Suppose $h:N\times[0,1]\to Z$ fixes $Y$, starts at the inclusion, ends in $Y$, and sends $N\cap L$ into $L$ at each time strictly below one. Let
\[
 P=\{\gamma:[0,1]\to Z:\gamma(0)\in Y,\ \gamma((0,1])\subset L\}
\]
with the compact-open topology. The germ of $U\cap L$ for $U$ shrinking to $Y$ in $Z$ is equivalent to the constant prospace $P$, over $L$ by terminal evaluation. The germ of $U$ itself is equivalent to $Y$. For $L=Z\smallsetminus Y$ this identifies $Z$ up to weak equivalence with the homotopy pushout of $Y\leftarrow P\to L$ via the two endpoint maps.
\end{proposition}
\begin{proof}
Let $P_U$ be the subspace of paths contained in $U$. It includes in $P$ by a homotopy equivalence. Indeed the open sets $\{\gamma:\gamma([0,1/k])\subset U\}$ cover $P$; the space $P$ is metrizable using uniform distance in a bounded compatible metric on $Z$. A locally finite partition of unity subordinate to that cover yields a positive continuous $\epsilon(\gamma)$ by averaging the associated numbers $1/k$. The largest active number is admissible, hence so is its average. Restricting paths to $[0,\epsilon(\gamma)]$ and reparametrizing gives the inverse, and interpolating this time with one gives the homotopies including on $P_U$. Starting points stay fixed. The inclusions are natural over $L$ for terminal evaluation; underlying equivalences are equivalences in a slice.

Set $W_U=\{z\in N:h(z,[0,1])\subset U\}$. This is open by compactness of the time interval, contains $Y$, and lies in $U$. The assignment is monotone and cofinal for shrinking. The reversed $h$-trajectory of $z\in W_U\cap L$ is a path in $P_U$ ending at $z$. On $P_{W_U}$ the other composite is homotopic over $L$ to the inclusion in $P_U$: at parameter $0<t\le1$ replace $\gamma|_{[0,t]}$ by $u\mapsto h(\gamma(t),1-u/t)$ and keep the rest. At $t=0$ keep $\gamma$. The formulas agree at $u=t$; continuity at $u=t=0$ follows uniformly in the deformation parameter from $h(y,v)=y$ for every $y\in Y$ and compactness of $[0,1]$. These formulas restrict under every shrinking. They exhibit $\{P_U\}\simeq\{U\cap L\}$ in prospaces. This proof includes nonconstant paths starting in $Y\cap L$ when the two parts overlap. The same restricted homotopy $h$ contracts the germ of $U$ to $Y$ in the pro-category. It identifies the structural map from the overlap to $Y$ with initial evaluation up to homotopy: on a path in $W_U$ the points $h(\gamma(t),1)$ run in $Y$ from $\gamma(0)$ to $h(\gamma(1),1)$.

For disjoint complementary parts, the open cover $Z=U\cup L$ recovers its weak homotopy type by the homotopy pushout of its overlap, by \cite[Theorem~1.1]{DI}. Apply this at every shrinking stage. Finite homotopy pushouts of synchronized prospaces are computed levelwise: mapping into each constant space exchanges the pushout for a finite limit and a filtered colimit of mapping spaces commutes with that limit \cite[Proposition~5.3.3.3]{HTT}. The resulting constant prospaces are equivalent, hence so are their underlying spaces in the homotopy category of spaces.
\end{proof}
Tameness alone need not furnish a cone chart. In Quinn's example \cite[p.~452]{Quinn}, countably many intervals of lengths $1/k$ have one endpoint in common, and their other endpoints tend to it. Linear collapse is a forward-tame deformation. In any cone neighbourhood an interior radial point lies on an embedded open interval through it. No free endpoint of an arm has that property. Those endpoints could only be on an outer level, contradicting continuity of the radial coordinate at their common limit. This example uses the general homotopically stratified setting, beyond manifold strata.

Let $X$ now be conically smooth, with a finite label poset. An exit path moves from a more singular stratum toward a more open one. Write $\Ex(X)$ for the resulting infinity-category. A \emph{recursive cone presentation} is specified as follows. One label gives an unstratified manifold. At each cut choose a minimal stratum $A$. The remainder is presented by a collared stratified space $W$ with distinguished face $H$, a proper conically smooth stratified fibre bundle $q:H\to A$, and a stratified identification of $X$ with $W$ joined, along $H$, to its fibrewise mapping cylinder, with $H\times0$ identified along $q$. Positive radial levels carry the product stratification and $A$ its original one. The pieces $W$ and $H$ have presentations on fewer labels. A previously cut outer face is ignored as a stratum. Its product collars commute with the other collars and are preserved by every surviving attachment and bundle projection. Old faces in the link are pulled back from the old faces of its base. The collar identification is a conical chart on the open side, so that the exit van Kampen and cone formulas apply.
\begin{proposition}[Reconstruction from recursive collars]\label{prop-recursive-exits}
Assign the empty category to an empty piece. On a single label take the ordinary singular homotopy type, including when ignored faces remain; passing to their interior gives the same type. Calling the resulting category $E$, assemble the levels by the following pushout in $\cat$:
\[
 E(X)=\operatorname{Sing}(A)
 \coprod_{E(H)\times\{0\}}
 (E(H)\times[1])
 \coprod_{E(H)\times\{1\}} E(W).
\]
Here $[1]$ is the category $0\to1$, the first map is induced by $q$, and the second uses the positive collar inclusion. Then $E(X)\simeq\Ex(X)$ compatibly with maps preserving this presentation. Its groupoid completion recovers the underlying weak homotopy type.
\end{proposition}
\begin{proof}
Delete the ignored outer faces first. The inclusion of the resulting interior, with the remaining stratification, is a stratified homotopy equivalence. In each of the finitely many collar coordinates choose an increasing function $f:[0,1)\to(0,1)$ with $f(u)\ge u$ and $f(u)=u$ past $2/3$. Interpolate linearly from $u$ to $f(u)$ and extend by the identity. The products commute and preserve remaining strata. The induced homotopy stays in a stratum on each point, hence is a homotopy through equivalences upon passage to exit paths. By the pullback condition on old faces, the restricted link bundle is a base change, and remains proper. The positive-radius inclusion of $H$ is linked to its old face map by the collar homotopy.

Cover the glued space by its cone neighbourhood and an enlarged open complement. Their overlap is the product of the link with an open interval and the second open piece retracts to the complement interior, preserving strata. Volpe's fibrewise cone formula \cite[Lemma~2.13]{Volpe} identifies the exit category of the first piece with the pushout of $\Ex(A)\leftarrow\Ex(H)\times\{0\}\to\Ex(H)\times[1]$: the two-stratum radial half-line has exit category $[1]$ and exit paths commute with products. The second endpoint corresponds to the positive part. Open excision \cite[Theorem~A.7.1]{HA}, also \cite[Corollary~2.17]{Volpe} for the tubular cover, now gives the displayed pushout with the actual exit categories of $A,H,W$. If $H$ is empty its cylinder contributes no arrows and this is a disjoint union, as is the original cut space. Starting at one label and inducting proves the assertion. Every map in the construction comes from a bundle map, an open inclusion or the collar homotopy, which gives the stated naturality. Groupoid completion preserves colimits; on the directed interval it gives the contractible interval. The resulting homotopy pushout of the underlying spaces is the open-cover pushout just used, also at each smaller cut.
\end{proof}

\paragraph{Flags of a deployment.}
In a geometric presentation by object spaces $\Sigma_i$ and incoming faces $\Sigma_{ij}\subset\Sigma_j$, a point of $\Sigma_{ij}$ is an arrow with specified source $s_{ij}:\Sigma_{ij}\to\Sigma_i$. Require incomparable incoming faces to be disjoint and
\[
 s_{jk}^{-1}(\Sigma_{ij})=\Sigma_{ik}\cap\Sigma_{jk},
 \qquad s_{ik}=s_{ij}s_{jk}\quad\text{there}.
\]
The first equality says where arrows compose and the second says where their composite starts. Subset incidence alone misses the second equality: take all three spaces and faces to be a two-point set, two source maps the identity and the third the transposition. If the sources are fibrations then the strict space of strings of arrows computes its iterated homotopy pullback. Consequently the flag nerve satisfies the Segal equivalences. Its only invertible arrows lie over equal labels, where arrows are identities, so it is complete. Spaces of objects retain their paths in this description.

\begin{proposition}[Flag presentation]\label{prop-exit-flags}
Assume the cut at each minimal label $i$ has boundary flag spaces given by the strings starting with one strict arrow out of $i$, and that this agreement is recursive including earlier faces and their maps. Then the category specified by the complete Segal nerve is also the category in Proposition~\ref{prop-recursive-exits}. \end{proposition}
\begin{proof}Write $D$ for the category on the other labels and $A$ for the space of objects at $i$. For each $a\in A$ let $M^a\to D$ be the category of outgoing arrows from $a$ with target in $D$, that is, the pullback of the undercategory along $D\hookrightarrow C$, with $C$ the category of flags. This is the left fibration classifying $d\mapsto\Map_C(a,d)$ \cite[\S2.1.2]{HTT}. These categories vary contravariantly in the space $A$; transport is by equivalences. Their total category $M$ over $A$ has maps $q:M\to A$ and $p:M\to D$. Its simplices with target string $d_0\to\cdots\to d_k$ are specified by a crossing arrow to $d_0$ with its variable source. Indeed the left-fibration comparison with $M_0\times^h_{D_0}D_k$ is the flag pullback identity just proved, and retaining the source gives $q$. Thus the hypotheses identify $M$ with the recursive category of the link.

To verify the pushout, fix functors $F:A\to V$, $G:D\to V$ to an infinity-category. Their extensions across the crossing arrows correspond to a family over $a$ of functors over $V$ from $M^a$ to $V_{F(a)/}$, with the base map $G p$. For fixed $a$ this assertion is the definition of the undercategory: a simplex with first vertex $a$ and remaining vertices in $D$ is precisely a simplex in $M^a$, and specifying its image amounts to specifying a simplex over the given target string in $V_{F(a)/}$. A simplex with several initial vertices in $A$ adds transport of $a$ by a string of equivalences. Pulling back the left fibrations along that string determines the incoming arrow at every initial vertex from its value at the last one, with contractible space of lifts of that transport. Compatibility along these strings is precisely taking the limit over $a\in A$ of the extension spaces above. This description also applies with an arbitrary parameter simplex of functors and hence computes the mapping space of extensions. By the undercategory description, the resulting family over $A$ is a coherent choice of arrows $Fq(m)\to Gp(m)$ over $M$, or a natural transformation $Fq\Rightarrow Gp$. These are exactly the maps out of the directed-cylinder pushout with the given restrictions. This proves the equivalence by its universal property and induction.\end{proof}
\begin{example}[The two-stratum sphere]\label{ex-sphere-exits}
Stratify $S^2$ by one closed point and its open complement. A small disk is its cone chart, its link is $S^1$, and the complement is contractible. Both endpoints of the directed collar assembly are therefore points. The mapping space from the closed point to the open point is $S^1$: the outgoing arrows form the link, and the target is contractible. The reverse mapping space is empty and the endomorphism spaces at the two points are contractible. After replacing mapping spaces by their components only one crossing arrow remains. After replacing them by their fundamental groupoids its automorphism group is $\mathbb Z$. Groupoid completion before truncation instead gives the homotopy pushout $*\leftarrow S^1\to *$, namely $S^2$.

This distinction is already made by Michel Hua, after pages~38--42 of Grothendieck's cote~151 \cite[pp.~375--376]{Hua}. For a discrete abelian band $A$, one can see the group $H^2(S^2;A)=A$ directly in the gluing: a disk and its complementary open disk have an annular overlap. Neutralizations of an $A$-banded gerbe on the two disks differ on the overlap by an $A$-torsor, whose monodromy is an element of $A$. Every element occurs and none is changed by a torsor on a disk. This is precisely the boundary isomorphism in the Mayer--Vietoris sequence, or the usual description by descent of gerbes \cite[Theorem~2.7, Remark~3.1]{Gerbes}.\end{example}

\begin{corollary}[Truncated exodromy]\label{cor-truncated-exits}
Whenever exodromy identifies constructible sheaves with functors on $\Ex(X)$ and stalks with evaluations, restricting to $n$-types gives
\[
 \operatorname{Cons}_{\le n}(X)\simeq\Fun(\Ex(X),\Sps_{\le n})
          \simeq\Fun(h_{n+1}\Ex(X),\Sps_{\le n}).
\]
\end{corollary}
\begin{proof}The first equivalence restricts exodromy objectwise, using identification of stalks with evaluations. The second equivalence is the universal property of the homotopy $(n+1)$-category, since mapping spaces between $n$-types are $n$-truncated \cite[Proposition~2.3.4.12]{HTT}.\end{proof}
In Lurie's original version $X$ is paracompact, locally of singular shape and conically stratified over a poset with the ascending chain condition \cite[Theorem~A.9.3, Remark~A.9.7]{HA}. For conically stratified spaces with locally weakly contractible strata, Porta and Teyssier's coefficient theorem gives functoriality for all stratified maps in its coefficient range \cite[Theorem~2]{PT}. Haine, Porta and Teyssier show stability of exodromic spaces under coarsening and establish the subanalytic case \cite[Theorems~0.3.1 and~0.4.2]{HPT}. Tetik describes exit paths of linked smooth manifolds over a depth-one poset \cite[Theorems~5.1 and 6.14]{Tetik}. Waas gives model structures for the general stratified homotopy hypothesis \cite[Theorem~B]{Waas}; Fourel's identification of a Morse flow category with an exit category uses the Morse stratification and a locally trivial metric \cite[Theorem~1]{Fourel}. Proposition~\ref{prop-recursive-exits} uses the actual cone bundles at successive cuts. These statements have different geometric inputs.

\section{Scope, checks and method}
The pointwise theorem is a converse for all sheaves of a fixed height. If one tests only a particular local system or the homotopy type of the union, a nontrivial membership group can act invisibly. For unbounded ordinary sheaves on an arbitrary space our stalk proof gives terminality of the hypercompletion of the colimit. Terminality before hypercompletion is a separate condition. In a proposed geometric deployment the unresolved input can instead be the existence of mutually compatible collars on its links; subset incidence and tameness do not construct them.

For the intersection bound we evaluated the boundary maps over $\mathbb F_2$ on all faces of the simplices for $0\le n\le4$, retaining and deleting their top faces. Deletion produced the additional class in degree $n+1$ in each case. The proof for all $n$ uses the sphere, independently of that calculation. For the linear flag the two normal arrows have ranks one and two; exchanging the labels of two constant maps provides a contrasting isomorphism test. Enumeration from leg assignments, vertex weights and edge multisets gave the four positive graph counts in the proof. In the first negative marked genus-one case $(1,4)$ it found 163 graph types and 21 unordered distinct pairs with common refinements and no greatest one. The examples in the proof handle every larger negative type without enumeration. None of these computations is a formal verification of an infinity-categorical or geometric theorem.

The mathematics and text were produced by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 3 December 2026, from tube and graph arguments it had produced in November 2026. Claude Opus~5.5 (Anthropic) at effort high checked the least-index cover argument and an earlier form of the prescribed-incidence counterexample on 23 November 2026. GPT-6 Astra (OpenAI), ChatGPT Pro mode, also checked the statements of the pointwise theorem and of the graph classification separately. Claude Opus~5.5 (Anthropic) at effort max read the whole text before posting. The \href{\workbenchurl}{workbench} contains the finite computations; the \href{\recordurl}{record index} gives their permanent home.

\end{document}